\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfoutput\pdfoutput=1\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.25in,textheight=9in,centering,headheight=14pt,headsep=18pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,tabularx,array,longtable,multirow}
\usepackage{xcolor,graphicx,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,patterns,decorations.pathreplacing,matrix,backgrounds}
\usepackage{enumitem}
\usepackage{placeins}
\usepackage{caption}
\definecolor{Ink}{HTML}{22364B}
\definecolor{Blue}{HTML}{285D8F}
\definecolor{Teal}{HTML}{007D79}
\definecolor{Rust}{HTML}{A64836}
\definecolor{PaleBlue}{HTML}{EDF3F8}
\definecolor{PaleTeal}{HTML}{EAF5F2}
\definecolor{PaleRust}{HTML}{F9EEE9}
\definecolor{Ochre}{HTML}{A5752E}
\definecolor{PaleOchre}{HTML}{F7F0E4}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=Blue,citecolor=Blue,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},pdfsubject={Mathematics; eren321@gmail.com}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newtheorem{question}[theorem]{Question}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{remark}
\numberwithin{equation}{section}
\setlist{itemsep=3pt,topsep=5pt}

\tikzset{>=Latex, every node/.style={font=\small}, map/.style={->,thick,Blue}, block/.style={draw=Blue,rounded corners=2pt,fill=PaleBlue,inner sep=5pt,align=center}, note/.style={align=left,font=\footnotesize}, edge/.style={thick,Blue}}
\allowdisplaybreaks[1]
\newcommand{\Q}{\mathbb Q}\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}

\newcommand{\go}[2]{\hyperref[#1]{#2\,\ref*{#1}}}
\newcommand{\proofat}[1]{\hyperref[#1]{proof}}

\newcommand{\sset}{\mathcal S}
\title[Minimal Kochen--Specker obstructions]{Infinitely many minimal Kochen--Specker\\ obstructions in dimension three}
\author{Eren Ercan}\email{eren321@gmail.com}
\date{28 December 2026}
\subjclass[2020]{Primary 81P13, 11D09, 05C15}
\hypersetup{pdftitle={Infinitely many minimal Kochen--Specker obstructions in dimension three}}
\keywords{Kochen--Specker theorem, orthogonality graphs, minimal obstructions, semilocal rings}
\hypersetup{pdftitle={Infinitely many minimal Kochen-Specker obstructions in dimension three},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
For a positive integer $N$, allow the rational lines in three dimensions
whose primitive squared lengths divide powers of $N$. Call $N$ minimal if
one cannot select exactly one line in each orthogonal triple but can
do so for every proper divisor. We construct infinitely many minimal
$N$ with pairwise greatest common divisor six and bounded numbers of
prime factors. For some $\alpha>0$ one can take at least $B^\alpha$
of them below $B$ for all large $B$. This answers the antichain
question of Cortez, Morales and Reyes in the least possible dimension.

One finite orthogonality graph gives the obstruction over every
semilocal subring of the rationals in which six is invertible.
All other semilocal subrings admit a colouring. This criterion
still holds if the number of omitted primes up to $x$ is
$o(\sqrt x)$. The proof varies a single line in a coordinate plane by
a polynomial construction.
\end{abstract}
\maketitle
{\small\tableofcontents}
\par\medskip
\noindent{\large\bfseries Results and proofs}\par\smallskip
{\small\setlength{\tabcolsep}{4pt}
\noindent\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.26\linewidth}>{\raggedright\arraybackslash}Xp{.17\linewidth}@{}}
\toprule
\textbf{Domain}&\textbf{Conclusion}&\textbf{Proof}\\\midrule
Finite prime sets & Infinitely many minimal obstructions of bounded size &\hyperref[proof:A]{Theorem A}\\
Subrings of $\Q$ & A criterion when few primes are omitted &\hyperref[proof:B]{Theorem B}\\
Commutative rings & A finite test by symmetric projections &\go{thm:ring}{Theorem}\\
Random prime sets & Almost sure criterion even for probabilities tending to zero &\go{cor:random}{Corollary}\\
Three more primes & Minimality of $6p$ for $p=173,317,461$ &\go{prop:more}{Proposition}\\
\bottomrule
\end{tabularx}}
\medskip

\section{Which primes must a measurement use?}\label{sec:start}
Write $Q(v)=v\cdot v$. For a set $S$ of primes let $\sset(S)$
consist of the lines in $\Q^3$ with a primitive integer representative
$v$ for which all prime factors of $Q(v)$ belong to $S$.
Write $S_3(N)$ when $S$ is the set of prime factors of $N$.
A \emph{colouring} selects exactly one member of each orthogonal
triple, or \emph{frame}. Two perpendicular lines cannot both be
selected, since the cross product completes them to a frame and its
squared length is the product of theirs.

Call $N$ \emph{minimal} if $S_3(N)$ is uncolourable and $S_3(d)$
is colourable for every proper divisor $d$ of $N$. Such integers are
squarefree. For instance $30$ is minimal \cite{CMR}. One can delete
the prime five, provided one knows which other primes will take its
place. How often can one repeat the deletion?
\begin{maintheorem}\label{main:min}
There are infinitely many minimal integers with pairwise gcd six and
at most $k$ prime factors, for an absolute $k$. For some $\alpha>0$
and all sufficiently large $B$, at least $B^\alpha$ such integers
can be chosen below $B$.
\end{maintheorem}
The two common primes are compulsory. Omitting either one allows
a colouring \cite{BMR}, and using just the two allows one as well
\cite{Coshida}. In dimensions one and two the choice is immediate,
since in a plane a line has only one perpendicular line.

\newpage
\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\lab/\tone in {0/v/Blue,3.1/h/Teal,6.2/y/Blue}{
\node[circle,minimum size=6.2mm,fill=\tone,text=white] (\lab) at (\x,1.37) {$\lab$};}
\foreach \a/\b/\lab/\cc in {0/2.8/b/Blue,0/0/c/Blue,3.1/2.8/p/Teal,3.1/0/q/Teal,4.65/0/u/Blue,4.65/2.8/w/Blue}{
\node[circle,draw=\cc,thick,minimum size=6.2mm] (\lab) at (\a,\b) {$\lab$};}
\foreach \a/\b/\lab in {1.55/2.8/D,1.55/0/E}{
\node[circle,minimum size=6.2mm,fill=Rust,text=white] (\lab) at (\a,\b) {$\lab$};}
\foreach \x/\y in {b/D,D/p,c/E,E/q,u/h,h/w}{\draw[Ink,thick](\x)--(\y);}
\foreach \x/\y in {v/b,v/c,v/u,y/w,h/p,h/q}{\draw[->,thick,Blue](\x)--(\y);}
\draw[Ink,thick] (w) to[bend left=22] (u);
\draw[Rust,very thick] (D)--(E);
\node[fill=white,inner sep=1pt,text=Rust] at (1.55,1.37) {$\perp$};
\draw[Ink!30](6.85,-.37)--(6.85,3.16);
\node[text=Ink,anchor=west] at (7.27,2.8) {$v,y$ selected};
\node[text=Ink,anchor=west] at (7.27,2.05) {$u,w$ excluded, forcing $h$};
\node[text=Ink,anchor=west] at (7.27,1.30) {$b,c,p,q$ excluded};
\node[text=Rust,anchor=west] at (7.27,.55) {$D,E$ both forced};
\end{tikzpicture}
\caption{How to replace a perpendicular pair. Each arrow excludes its
endpoint when its source is selected. Three frames force the filled
vertices $h,D,E$. Since $D\perp E$, the lines $v,y$ cannot both be
selected. The position of $y$ can now vary in a coordinate plane.
The formulas are in \go{sec:family}{Section}.}\label{fig:link}
\end{figure}
\medskip

Let $R=\Z[S^{-1}]$. Then $\sset(S)$ parametrizes the rank-one
symmetric projections over $R$. Indeed the matrix of a line is
$vv^{\mathsf t}/Q(v)$, and for each prime some diagonal numerator
is a unit locally. Conversely a symmetric idempotent of rank one
over $R$ projects onto its image line over $\Q$. Every unital
subring of $\Q$ has this form, since a reduced fraction gives the
inverse of its denominator by B\'ezout.
\begin{maintheorem}\label{main:cof}
Let $T$ be the set of primes outside $S$, and write
$T(x)=\#\{\ell\in T:\ell\le x\}$. Suppose
\[
        \sum_{\ell\in T} 1/\ell<\infty,\qquad
        \liminf_{x\to\infty} T(x)/\sqrt{x}=0 .
\]
Then $\sset(S)$ is colourable precisely when $6$ is not a unit in
$R$. A single finite graph without a colouring has a faithful
orthogonality realization in every uncolourable case.
\end{maintheorem}
Thus a colourable ring inverting six with $\sum_{\ell\in T}1/\ell<\infty$
must omit at least $c_R\sqrt{x}$ primes up to $x$ for all large $x$.
The hypotheses of Theorem~\ref{main:cof} hold in particular when $T(x)=o(\sqrt{x})$.
Here faithful means distinct lines with precisely the prescribed
orthogonalities. In particular the criterion holds for all semilocal
subrings of $\Q$, since the omitted primes index their nonzero
maximal ideals. The field $\Q$ itself corresponds to omitting none.

\subsection*{Previous work}
Ben-Zvi, Ma and Reyes \cite[Theorem 3.4]{BMR} obtain colourings by
reduction to $\F_2$ and $\F_3$. Cortez, Morales and Reyes
\cite[Theorems 1 and 10]{CMR} determine the corresponding condition
for morphisms on \emph{all} symmetric matrices and for projections
over individual prime localizations. For projections over
$\Z[1/N]$ they ask which $S_3(N)$ are colourable.
Their first closing question \cite[pp.~16--17]{CMR} asks for
an infinite divisibility antichain of squarefree uncolourable
integers in some fixed dimension. In dimension six the primes
$3\bmod4$ work \cite{Directions}. Theorem~\ref{main:min} gives
minimal examples already in dimension three, where every example
has at least three prime factors.

The starting point here is Eriksson's obstruction at
$174=6\cdot29$ \cite{Eriksson}. He also finds $318$ and a
seven-element antichain. Coshida \cite[Theorem 2.5]{Coshida}
constructs a colouring at six using a tree of rotations.
We use the congruence proof from \cite[\S5]{Directions}.
Our main step is to isolate one perpendicular pair in the
obstruction at $174$. We keep the exclusion of a joint choice
while varying the arithmetic of one endpoint.
Figure~\ref{fig:link} uses the two forced choices in
Clifton's construction \cite{Clifton}, followed by a third frame.
Such exclusions are also called $01$-gadgets \cite{Ramanathan}.

\section{The two choices in a coordinate plane}\label{sec:plane}
We give the finite argument first. All vectors here denote lines.
Include the signed permutations of every relation used, and
complete every perpendicular pair to a frame by its cross product.
In particular include the coordinate frame and the frames consisting
of one axis and the two diagonals in its perpendicular plane.
\begin{lemma}\label{lem:plane}
Let $y=(r,s,0)\ne0$ and $v=(2,-5,5)$. Suppose that $v$ and $y$
cannot both be selected, and the same holds for their simultaneous
signed permutations. A finite list of frames then gives a
contradiction. Apart from the assumed exclusions, all the frames
use only squared lengths supported on $2,3$ or dividing powers
of $6Q(y)$.
\end{lemma}
\begin{proof}
By symmetry select $e_1$. Independent changes of sign in the other
two coordinates let us select $(1,-1,0)$ and $(1,0,-1)$.
Besides $e_2,e_3$ this excludes the four lines
\[
 A=(1,1,0),\quad B=(1,0,1),\quad
 C=(0,1,1),\quad D_0=(0,1,-1).
\]
If $(1,5,-1)$ were selected, it would exclude $(4,-1,-1)$ and
$(1,-1,-4)$. Pairing these respectively with $D_0,A$ forces
$(1,2,2)$ and $(2,-2,1)$, which are perpendicular.
Thus the frame through $B$ and $(1,5,-1)$ forces
$L=(5,-2,-5)$.

Now $L$ excludes $(s,r,0)$ by the hypothesis, using the transformation
$(x_1,x_2,x_3)\mapsto(-x_2,-x_1,-x_3)$. As $e_3$ is unselected,
the line $(r,-s,0)$ is selected. It excludes $M=(2,5,-5)$
by the sign change in the last two coordinates. This proves the
implication
\[
 L\text{ selected}\quad\Longrightarrow\quad M\text{ unselected}.
\]
Reflection in the second coordinate gives the same implication for
$L'=(5,2,-5)$ and $M'=(2,-5,-5)$, using only the value of $e_3$
and the assumed exclusions.

Read the table downwards. The last three entries in each row form
a frame. The third entry is excluded by the first, and the second
was excluded at the start. The two rows marked by an asterisk use
the implications just proved. In all other rows the first and third
entries are perpendicular.
\[
\begin{array}{@{}cccc@{}}
\toprule
\text{Selected}&\text{Fixed zero}&\text{New zero}&\text{Forced choice}\\\midrule
 L^*&C&M&(5,-1,1)\\
 (5,-1,1)&B&(1,4,-1)&(2,-1,-2)\\
 (2,-1,-2)&C&(1,-2,2)&(4,1,-1)\\
 (4,1,-1)&B&(1,-5,-1)&L'\\
 (L')^*&D_0&M'&(5,1,1)\\
 (5,1,1)&B&(1,-4,-1)&(2,1,-2)\\
 (5,1,1)&A&(1,-1,-4)&(2,-2,1)\\
 \bottomrule
\end{array}
\]
The last two choices are perpendicular. The fixed vectors have
squared lengths among $1,2,9,18,27,54$. The two moving directions
in each coordinate plane both have squared length $Q(y)$.
\end{proof}

\section{Varying the perpendicular pair}\label{sec:family}
At $y=(5,2,0)$ the hypothesis of Lemma~\ref{lem:plane} follows from
$v\perp y$. We want to move $y$ off this line. If $v,h$ are two
inputs, a line $D$ will be forced by selecting both inputs whenever
$v\times D$ and $h\times D$ are nonzero perpendicular vectors.
The relevant equation is
\begin{equation}\label{eq:dot}
  Q(D)(v\cdot h)=(v\cdot D)(h\cdot D).
\end{equation}
With $v$ fixed this is linear in $h$. Two perpendicular choices of
$D$ therefore determine a possible $h$ by linear algebra.

For the two choices and their common solution take
\[
\begin{aligned}
 D&=(1,-1,1),& E&=(-2,t-1,t+1),\\
 h&=(-t,-2t^2+t-6,-2t^2-t-6),&&\\
 u&=v\times h=(20t^2+60,4t^2-3t+12,-4t^2-3t-12).
\end{aligned}
\]
Indeed $v\cdot h=-12t$, while $h\cdot D=-3t$ and
$h\cdot E=-4t(t^2+3)$. Set
\[
 b=v\times D,\quad p=h\times D,\qquad c=v\times E,\quad q=h\times E.
\]
The frames $(b,D,p)$ and $(c,E,q)$ preclude selecting $v,h$
together. To pass from $h$ to a line in the plane $x_3=0$, put
$w=h\times u$ and intersect $w^\perp$ with that plane to obtain
\begin{equation}\label{eq:y}
\begin{aligned}
 y&=u_3h-h_3u=(r,s,0),\\
 r&=40t^4+24t^3+243t^2+72t+360,\\
 s&=16t^4+90t^2+144 .
\end{aligned}
\end{equation}
Selecting $v,y$ excludes $u,w$ and forces $h$ in $(u,h,w)$.
This is precisely the contradiction of Figure~\ref{fig:link}.

Define
\begin{equation}\label{eq:P}
\begin{gathered}
 J=t^2+3,\qquad K=3t^2+8,\qquad L=8t^2+27,\\
 H=8t^4+51t^2+72,\qquad Y=r^2+s^2,\qquad P=JKLHY .
\end{gathered}
\end{equation}
\begin{proposition}\label{prop:poly}
For every integer $t$ the set $S_3(6P(t))$ is uncolourable.
For coprime integers $a,b_0$ with $b_0>0$ the same holds with
$P(t)$ replaced by $P^*(a,b_0)=b_0^{18}P(a/b_0)$.
One finite uncolourable graph works faithfully in the rational
family apart from finitely many ratios.
\end{proposition}
\begin{proof}
The squared lengths are
\[
\begin{array}{c|rrrrr}
 z&D&E&h&u&y\\
 Q(z)&3&2J&H&18KL&Y\\ \midrule
 z&b&c&p&q&w\\
 Q(z)&18&36K&24J^2&18JK&18HKL
\end{array}
\]
They follow by expansion or from
$Q(x\times z)=Q(x)Q(z)-(x\cdot z)^2$. The entries are positive
on the real line. Apply Lemma~\ref{lem:plane}. To homogenize,
multiply each vector by $b_0$ to the degree of that vector,
meaning the maximum degree of its entries, and then complete pairs
by cross products. In the table every squared length has twice
the degree of its vector. Thus only the homogeneous factors of
$P^*$ and the primes two and three occur, even at primes dividing
$b_0$. Passing to primitive representatives only removes factors.

Take the full graph over $\Q(t)$, identifying proportional vectors.
All required frames survive this identification, and the proof
uses only frames. Vanishing of a cross product or a dot product
that is generically nonzero occurs at only finitely many rational
parameters. All other specializations are faithful.
\end{proof}

\section{Localizations and symmetric projections}\label{sec:rings}
The arithmetic fact we need is
\begin{equation}\label{eq:two}
 P(0)=2^{12}3^{10}\cdot29,\qquad
 P(1)=2^2\cdot5\cdot7\cdot11\cdot13\cdot131\cdot46817.
\end{equation}
In particular their gcd is four. At $t=0$ the moving line is
$(5,2,0)$, and $t=1$ handles the exceptional prime $29$.
For finitely many omitted primes greater than three we can choose
a single integer $t$ by the Chinese remainder theorem. An entire
arithmetic progression is available, so we can avoid the finitely
many exceptional specializations in Proposition~\ref{prop:poly}.

\begin{lemma}\label{lem:six}
Omitting two or three permits a colouring. The set $S_3(6)$
also admits a colouring.
\end{lemma}
\begin{proof}
We recall the reduction argument of \cite{BMR}. If two is omitted,
the three representatives reduce to an orthonormal basis modulo two.
The all-ones vector is perpendicular to no unit vector, so only
the three axes occur. Choose the first axis.
If three is omitted, the nonisotropic lines modulo three are the
axes and the two diagonals in each coordinate plane. Two diagonals
from different planes cannot be perpendicular. Every frame thus
consists of the axes or of one axis and the diagonals in its
perpendicular plane. Choose the first axis and one diagonal in
each plane containing it.

For $S_3(6)$ use the following specialization of
\cite[\S5]{Directions}. The squarefree part of $Q(v)$ lies in
$\{1,2,3,6\}$. For odd squared length choose a vector precisely
when its only odd entry is the first. For even squared length there
are two odd entries by primitivity. If the even entry is first,
choose the vector precisely in class six. Otherwise choose it when
its odd entries agree modulo four.

The classes in a frame multiply to a square by the determinant.
With three odd classes, reduction modulo two gives the axes.
Otherwise the two even classes have the same even position $i$
by orthogonality. The third vector has odd support $\{i\}$ or
all three positions. If $i\ne1$, exactly one of the two even
vectors passes the congruence test, since the two products of odd
entries add to zero modulo four. If $i=1$ and the classes differ,
the third class is three, hence all its entries are odd modulo two
by reduction of the norm modulo eight. Exactly the class-six vector
is selected. If the classes coincide, the third class is one,
so its representative has odd support $\{1\}$. The repeated class
cannot be six. Otherwise a rational orthogonal change taking the
unit representative of the third line to an axis would give six as
a sum of two rational squares. This is impossible by the valuation
at three. The orthogonal change can be made by reflecting in the
difference of two unit vectors when they differ.
\end{proof}

\subsection*{How many primes must be omitted?}
Keeping a separate parameter for the last frame will reduce the
largest degree in the count from eight to four. We first record the
count in a form that allows this second choice.
\begin{lemma}\label{lem:avoid}
Assume the hypotheses on $T$ in Theorem~\ref{main:cof}. Let $F$
be a product of integral binary forms of positive degrees at most
four. Suppose that for each $\ell\in T$ some residue direction has
$F\ne0\bmod\ell$. Then there are infinitely many coprime positive
pairs $(a,b_0)$ with $F(a,b_0)$ nonzero and divisible by no prime
in $T$.
\end{lemma}
\begin{proof}
Use reduced fractions $0<a/b_0<1$ with
$b_0\le X$. Each $\ell\in T$ divides the value of $F$ on at most
$m=\deg F$ residue directions in $\PP^1(\F_\ell)$. Let
$\rho_\ell<\ell+1$ be their number.
For fixed $z$ the proportion of the fractions avoiding all these
primes up to $z$ tends to
\[
             \prod_{\substack{\ell\in T\\\ell\le z}}
                \left(1-\frac{\rho_\ell}{\ell+1}\right).
\]
Indeed, for a fixed modulus equal to the product of these primes,
the primitive pairs are asymptotically uniform on residue pairs
nonzero at each prime. Count lattice points in the triangle
$0<a<b_0\le X$ in each such class, inserting
$\sum_{d\mid(a,b_0)}\mu(d)$ for coprimality. Only $d$ prime to the
modulus occur, with total boundary error $O_z(X\log X)$.
There are asymptotically $X^2/(2\zeta(2))$ primitive pairs.
The products are bounded below by a positive constant because
$\sum_{\ell\in T}1/\ell<\infty$.

Two distinct fractions in the same residue direction have
difference at least $\ell/X^2$, by taking their determinant.
Each direction therefore costs at most $1+X^2/\ell$ fractions.
Discard the finitely many rational zeros. Each factor of $F$
has absolute value at most $C X^4$ for some fixed $C$. The number
lost at primes above $z$ is bounded by
\[
              m T(C X^4)+m X^2\sum_{\substack{\ell\in T\\\ell>z}}
                       1/\ell .
\]
Take $z$ large, then take $X$ along a sequence on which
$T(C X^4)=o(X^2)$. A positive proportion remains.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:cof}]\phantomsection\label{proof:B}
By Lemma~\ref{lem:six} assume $2,3\notin T$. Substitute
$t=35a/b_0$ in $JKLH$ and homogenize to degree ten. Apply
Lemma~\ref{lem:avoid} to this product with the two extra linear
factors $a,b_0$. At five and seven take $a=b_0=1$ and use
\eqref{eq:two}. At larger primes one may take $t=1$ except at
$11,131$, the only such prime factors of $J(1)K(1)L(1)H(1)$.
At both exceptions $t=2$ works.
Thus we have infinitely many choices of $t$ for which the vectors
up to and including $w$ in the proof of Proposition~\ref{prop:poly}
belong to $R^3$ and have squared lengths in $R^\times$.

If $v$ is selected, both $h$ and $u$ are excluded. The frame
$(u,h,w)$ forces $w$. Hence every allowed line in
$\langle h,u\rangle$ is excluded. This is the extra freedom we need.
For a new pair of integers $a,b_0$ take
\[
 h'=b_0 h+a u,\quad u'=v\times h',\quad
 w'=h'\times u',\quad y'=u'_3 h'-h'_3 u'.
\]
The three squared lengths $Q(h'),Q(u'),Q(y')$ are forms of
degrees $2,2,4$. Their product is nonzero as a polynomial since
at $(a,b_0)=(0,1)$ it is positive over the reals. Clear
denominators by units of $R$. At five and seven the same choice
$(0,1)$ works on reduction, since $t\equiv0$ and
$P(0)$ is prime to both.

At a larger omitted prime, $d=v\cdot h=-12t$ is nonzero.
The three vectors $v,h,u$ remain independent since their
determinant is $Q(u)$. Put $\pi(x)=v_3x-x_3v$, a linear map onto
the coordinate plane with kernel the span of $v$. In $y'$ the
coefficients of $b_0^2,ab_0,a^2$ are respectively
\[
             y,\qquad d\pi(h),\qquad d\pi(u)+Q(v)y .
\]
Indeed $v\times u=dv-Q(v)h$. Thus the coefficients span the
coordinate plane. Over an algebraic closure $Q(y')$ is the product of two linear forms
in the entries of $y'$, and neither vanishes identically. Hence $Q(y')$ is nonzero.
The other two squared lengths are nonzero polynomials by their
values at $(0,1)$. Their product with $Q(y')$ has degree eight,
so misses some residue direction. Lemma~\ref{lem:avoid} applies
a second time.

With all three squared lengths units, $Q(w')$ is a unit too.
Selection of $v$ excludes $h'$ by $w$ and excludes $u'$ directly.
It forces $w'$, excluding $y'$. Apply Lemma~\ref{lem:plane}
with $y'$ in place of $y$. All required pairs again have allowed
cross products. For faithfulness form the graph over the two
independent parameters $t,a/b_0$. Only finitely many $t$ make
any generically nonzero test vanish identically in the second
parameter. Exclude these first and then the finitely many bad
values of $a/b_0$. This proves the assertion.
\end{proof}

The ring argument only requires a single unit value of a polynomial.
Recall that a commutative ring is \emph{local-global} if a polynomial
over it taking a unit value locally at every maximal ideal takes a
unit value in the ring. This holds for semilocal rings by the Chinese
remainder theorem. We take rings with $1\ne0$.
\begin{theorem}\label{thm:ring}
Over every commutative local-global ring with $6$ invertible,
a finite family of rank-one symmetric idempotents in size three
has no binary assignment of sum one on each orthogonal decomposition
of the identity. The same conclusion holds over any commutative
ring where $6P(t)$ is a unit for some $t$.
\end{theorem}
\begin{proof}
Equation \eqref{eq:two} gives a unit value of $P$ in each localization,
hence in the ring in the first case. Use the integer polynomial
vectors of Proposition~\ref{prop:poly} directly, without cancelling
any scalar. Every squared length in the construction is a unit.
The dot product identities are polynomial identities over $\Z$.
In each frame the column matrix $U$ has $U^{\mathsf t}U$ diagonal
and invertible, hence $U$ is invertible. Thus
$U(U^{\mathsf t}U)^{-1}U^{\mathsf t}=I$ expresses the required sum of
rank-one projections. The signed permutations, sign identifications
and displayed frame relations already give the contradiction.
Identifications of projections in different frames can only impose
further equalities of their values.
\end{proof}

For a subring of $\Q$ the criterion in Theorem~\ref{main:cof} is
also the criterion for all symmetric projections. A colouring of
lines extends by complement to rank two and by $0,1$ on zero and
the identity. To check this, an orthogonal decomposition of the
identity over $\Q$ has ranks $1+1+1$, $1+2$ or $3$ after deleting
zero terms. Conversely, restricting any such colouring gives one
on the lines. In particular, for a semilocal subring of $\Q$ a
colouring exists exactly when it exists over some residue field. Indeed
a quotient $\F_2$ or $\F_3$ suffices by \cite{BMR}, and otherwise
Theorem~\ref{thm:ring} applies both to the ring and to every
residue field.

\section{Many disjoint choices of primes}\label{sec:sieve}
For the qualitative antichain, start with the excluded primes
empty. At each step use \eqref{eq:two} and the Chinese remainder
theorem to avoid every prime greater than three used so far.
Take a minimal divisor of $6P(t)$ giving an obstruction.
By Lemma~\ref{lem:six} this divisor contains two and three and
at least one new prime. To bound the number of new primes we need
a small amount of sieving. We include the argument.

\begin{lemma}\label{lem:sieve}
For some constant $\eta>0$ and all sufficiently large $X$, at
least $cX/(\log X)^{18}$ integers $1\le t\le X$ satisfy
\[
             \ell\nmid P(t)\qquad (3<\ell\le X^\eta,\ \ell\text{ prime})
\]
with $c>0$ independent of $X$.
\end{lemma}
\begin{proof}
Write $\nu(\ell)$ for the number of roots modulo $\ell$. Then
$\nu(\ell)\le18$ and $\nu(\ell)<\ell$ for $\ell>3$ by
\eqref{eq:two}. Put $z=X^\eta$ with $\eta$ to be fixed. Partition
the primes under consideration into the nonempty groups
\[
             z^{2^{-i-1}}<\ell\le z^{2^{-i}},\qquad i\ge0 .
\]
First work with independent uniform residues, so the indicators
$I_\ell$ of divisibility have means $\nu(\ell)/\ell$.
Mertens' estimates for primes give a common upper bound $A$
on the sum of the means in any group and a common positive lower
bound $a$ on the probability of no hits in one group. Indeed
$\sum_{\sqrt w<\ell\le w}1/\ell=O(1)$, and the finitely many primes
$\ell\le36$ have no factor $1-\nu(\ell)/\ell$ equal to zero.
The probability of no hits overall is
\[
             \prod_{3<\ell\le z}(1-\nu(\ell)/\ell)
                    \gg(\log z)^{-18}.
\]

For an even integer $k$ and $k_i=k+2i$, truncate the expansion of
$\prod(1-I_\ell)$ in group $i$ after degrees $k_i$ and $k_i+1$,
giving $U_i,L_i$. The Bonferroni inequalities put the indicator
of no hits between $L_i$ and $U_i$. In particular $U_i\ge0$.
Moreover
\[
 \mathbb E(U_i-L_i)\le A^{k_i+1}/(k_i+1)!,\qquad
 \mathbb E U_i\ge a .
\]
By telescoping, the indicator of no hits overall is at least
\[
          \prod_i U_i-\sum_i (U_i-L_i)\prod_{j\ne i}U_j .
\]
Choose $k$ so the sum of the displayed factorial bounds over
$i\ge0$ is at most $a/2$. Independence across groups shows that
the expectation of this lower bound is at least
$\frac12\prod_i\mathbb E U_i$.

Each monomial in the lower bound occurs only once. In the sum it
has one group of degree $k_i+1$, identifying its term uniquely.
The product $d$ of its primes satisfies
\[
 d\le z^{\sum_{i\ge0} (k+2i+1)2^{-i}}=z^{2k+6}.
\]
Counting actual integers by the Chinese remainder theorem gives
$X$ times the model expectation of the monomial with error at most
$\prod_{\ell\mid d}\nu(\ell)\le d$. The total error is
$O(z^{4k+12})$. Choose $\eta=1/(8k+24)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:min}]\phantomsection\label{proof:A}
For each surviving $t$ let $E_t$ consist of the prime factors
greater than three of $P(t)$. This set is nonempty by
Lemma~\ref{lem:six} and Proposition~\ref{prop:poly}. Since
$P(t)\ll X^{18}$, it has size at most $19/\eta$ for large $X$.
Each $\ell>X^\eta$ occurs for at most $18(X^{1-\eta}+1)$
parameters by counting its roots. Select one parameter and
remove all those whose sets meet its set. Repeating this gives
\[
               \gg X^\eta/(\log X)^{18}
\]
pairwise disjoint sets. Each gives a minimal divisor of
$6\prod_{\ell\in E_t}\ell$ containing both two and three and at
least one prime of $E_t$. Taking $X=(B/C)^{1/18}$ for a sufficiently
large constant $C$ proves the bound, for instance with
$\alpha=\eta/20$. For an infinite sequence with the same bound
on the number of factors, take $X^\eta$ at each stage larger than
all primes used at earlier stages.
\end{proof}

\begin{corollary}\label{cor:random}
Include primes $\ell>3$ independently with probabilities at least
$\ell^{-\tau}$ for some fixed $0<\tau<\alpha$. Almost surely,
for every finite alteration of the prime set the resulting system
is uncolourable if and only if both two and three are included.
\end{corollary}
\begin{proof}
Use the $B^\alpha$ disjoint sets of primes outside six in
Theorem~\ref{main:min}. Inclusion of each whole set has probability
at least $B^{-\tau}$. Even after discarding all sets meeting a
fixed finite list $F$ there are at least $B^\alpha-|F|$ independent
trials. The probability all fail tends to zero. Intersect the
probability-one events over the countably many $F$, and use
Lemma~\ref{lem:six} for the other implication.
\end{proof}
For probabilities equal to $\ell^{-\tau}$ the series of reciprocals
of included primes converges almost surely, by taking expectations.
Thus even this sparsity of the allowed set is compatible with
uncolourability after arbitrary finite deletions outside six.

\section{Three individual primes}\label{sec:more}
For $p>3$ outside $5\bmod24$, a congruence rule colours $S_3(6p)$
\cite[\S6]{Directions}. Within that progression the examples
$5,29,53$ are known \cite{CMR,Eriksson}. We record three further
cases. This last result is the only one using a computer check.

\begin{proposition}\label{prop:more}
The integers $1038$, $1902$ and $2766$ are minimal.
\end{proposition}
\begin{proof}
The proper divisors are covered by Lemma~\ref{lem:six}.
For the obstructions we use the frames of \cite[\S7]{Directions}
with longer products of rotations. The parameters satisfy
$p=a^2+b^2$ and $c^2+pd^2=2\cdot3^m$.
\[
\begin{array}{rrrrrrr|rrr}
\toprule
 p&a&b&c&d&m&l&\text{Lines}&\text{Frames}&\text{Pairs}\\\midrule
173&13&2&7&5&7&5&14461&9218&1824\\
317&11&14&13&1&5&3&1573&1010&384\\
461&19&10&5&1&5&3&1573&1010&384\\\bottomrule
\end{array}
\]
For each cyclic order $(n,r,s)$ of the axes and independent signs
$j,h$, put $g=r+hs$, $y=ar+hbs$, $z=-hbr+as$. Take the frames
\[
 (n,r,s),\qquad(n,r+s,r-s),\qquad
 (n+jg,r-hs,2n-jg),\qquad(n,y,z).
\]
Apply every word of length at most $l$ in $2tt^{\mathsf t}-3I$,
where $t$ runs through $(1,\pm1,\pm1)$. Omit adjacent repetitions
since each matrix squares to $9I$. Each step multiplies squared
lengths by nine. Identify primitive representatives up to sign.
For each word also apply it to the pairs
\[
             (u,cn+jdv),\qquad (u,v)=(y,z),(z,y).
\]
Keep a pair when both lines are in the list. They are perpendicular
and their completion by the cross product is allowed.

For reproducibility, the following describes the full finite check.
Select $e_1,(1,0,-1),(1,-1,0)$ as in Lemma~\ref{lem:plane}.
This normalization is valid for a colouring of the ambient set.
For each frame use one positive clause on all three lines and one
negative clause on each pair. Add a negative clause for each extra
pair. Each branch uses the same recursion.
\begin{enumerate}
\item Delete satisfied clauses and false literals. Force the literal
in any singleton clause. An empty clause ends the branch.
\item Try each value of an undecided variable with the preceding
propagation. A conflict forces the other value. Restart after
each such deduction.
\item When no deduction is made, split on a variable and check
both branches.
\end{enumerate}
The file \texttt{check\_prime\_links.py} constructs the table,
checks all squared lengths and dot products and performs this
recursion with integer arithmetic. It tries variables in decreasing
negative occurrence count, choosing a split by the product of the
two propagation counts. It can skip the remaining probes on
variables occurring negatively at most once. The three searches
end in $2,1,1$ conflicting leaves respectively.
\end{proof}

\subsection*{One additional prime}
The sieve in Theorem~\ref{main:min} bounds the number of additional
primes. When a single additional prime suffices it must belong to the
progression above. The first undecided case here is $101$.
\begin{question}
Is $S_3(6p)$ uncolourable for every prime $p\equiv5\bmod24$?
\end{question}

\end{document}